\documentclass[11pt,a4paper,oneside,reqno]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{newtxtext,newtxmath,microtype}
\usepackage[margin=28mm,top=29mm,bottom=29mm,headheight=15pt]{geometry}
\usepackage{xcolor,array,booktabs,enumitem,titlesec,fancyhdr}
\usepackage[unicode,bookmarksnumbered,linktoc=all]{hyperref}
\usepackage{bookmark}
\definecolor{ink}{HTML}{173846}
\definecolor{ocean}{HTML}{06645F}
\hypersetup{colorlinks=true,linkcolor=ocean,citecolor=ocean,urlcolor=ocean,
pdfauthor={Dongzhe Zheng},
pdftitle={The Hodge and Tate conjectures for a quartic K3 pencil},
pdfsubject={Products of quartic K3 surfaces of Picard number one and cubic fourfolds},
pdfkeywords={K3 surfaces, Picard number one, Hodge conjecture, Tate conjecture, Chow motives, cubic fourfolds}}
\renewcommand{\sectionmark}[1]{\markright{\S\thesection}}
\setlist{leftmargin=1.65em,topsep=3pt,itemsep=2pt}

\titleformat{\section}{\color{ink}\large\bfseries}{\thesection.}{.5em}{}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection.}{.5em}{}
\titlespacing*{\section}{0pt}{13pt plus 4pt minus 2pt}{6pt}
\titlespacing*{\subsection}{0pt}{10pt plus 3pt minus 2pt}{3pt}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{mainthm}{Theorem}

\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{corollary}[proposition]{Corollary}
\newtheorem{theorem}[proposition]{Theorem}
\theoremstyle{definition}
\newtheorem{remark}[proposition]{Remark}
\newtheorem{example}[proposition]{Example}
\newcommand\Q{\mathbb Q}
\newcommand\C{\mathbb C}
\newcommand\Z{\mathbb Z}
\newcommand\PP{\mathbb P}
\newcommand\LL{\mathbb L}
\newcommand\OO{\mathcal O}
\newcommand\F{\mathbb F}
\newcommand\bQ{\overline{\Q}}
\newcommand\one{\mathbf1}
\newcommand\pr{\mathrm{prim}}
\newcommand\SO{\mathrm{SO}}
\newcommand\Sign{\mathcal A}
\newcommand\id{\mathrm{id}}
\newcommand\et{\mathrm{\acute et}}
\newcommand\sym{\operatorname{Sym}}
\DeclareMathOperator{\CH}{CH}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Hdg}{Hdg}
\DeclareMathOperator{\MT}{MT}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Alt}{Alt}
\DeclareMathOperator{\Gr}{Gr}
\setlist[enumerate]{label=\textup{(\roman*)}}
\renewcommand{\subsectionmark}[1]{}
\begin{document}
\thispagestyle{plain}
\setlength{\abovedisplayskip}{9pt plus 2pt minus 4pt}
\setlength{\belowdisplayskip}{9pt plus 2pt minus 4pt}
\begin{center}
{\LARGE\bfseries\color{ink}
The Hodge and Tate conjectures for a quartic K3 pencil\par}
\vspace{11pt}
{\large Dongzhe Zheng\par}
\vspace{4pt}
{\small December 25, 2026\par}
\end{center}

\begin{abstract}
We give explicit equations over \(\Q\) for a pencil of quartic K3 surfaces
and a companion pencil of cubic fourfolds. Every smooth fibre of either
pencil has finite-dimensional Chow motive in the sense of Kimura.
At all but finitely many rational parameters the K3 fibres have geometric
Picard number one. Their transcendental cohomology has rank \(21\),
the largest possible for a projective K3 surface, and its Hodge group
is the full special orthogonal group. Every finite product of these
K3 surfaces, with repetitions allowed, satisfies the rational Hodge
conjecture and the Tate conjecture for every prime \(\ell\).

The assertions for K3 surfaces extend to algebraic parameters of bounded
degree, with a finite exceptional set depending only on the degree bound.
On the twenty-first power of a K3 surface as above, we construct a
determinant cycle whose class lies outside the algebra generated by
Hodge classes on smaller powers. The analogous cycle for a cubic
fourfold in our pencil has codimension \(44\) on its twenty-second power.

On a common set of rational parameters of height density one, both
conjectures hold for all mixed products from the two pencils.
We also give an explicit sequence of rational parameters for which
the K3 surfaces are pairwise non-isogenous after finitely many exclusions.
On all mixed products of the remaining fibres we lift the full Hodge
ring to the Chow ring over \(\Q\) with rational coefficients, compatibly
with projections, permutations and diagonals.
\end{abstract}

\section{Introduction}\label{sec:intro}

For the quartic pencil \(S(t)\) below, a single finite set
\(E_{\rm rat}\subset\Q\) suffices for all products. For every \(n\ge1\) and
every choice of \(t_1,\ldots,t_n\in\Q\setminus E_{\rm rat}\), the product
\[
                 S(t_1)\times\cdots\times S(t_n)
\]
satisfies the rational Hodge conjecture and the Tate conjecture
over \(\Q\) for every prime \(\ell\). The parameters may coincide.
For Kimura finite-dimensionality the only hypothesis on a fibre
is smoothness.

For a complex projective K3 surface \(S\), the orthogonal complement
\(T(S)\) of the divisor classes in \(H^2(S,\Q)\) has rank
\(22-\rho(S)\), where \(\rho(S)\) is the Picard number.
Every \(S=S(t)\) with \(t\in\Q\setminus E_{\rm rat}\) attains the maximal
transcendental rank \(21\). More precisely,
\[
       \rho(S)=1,\qquad T(S)=H^2_{\pr}(S,\Q),\qquad
       \operatorname{Hg}(T(S))=\SO(T(S)).
\]
Here \(\operatorname{Hg}\) denotes the Hodge group. Monodromy gives
the last equality. After complexification this is the standard
representation of \(\SO_{21}\), just as for a very general quartic
in the full moduli space.

On \(S^n\) for \(n\le20\), hyperplane classes and pairwise diagonals
generate all rational Hodge classes. On \(S^{21}\) Weyl's first
fundamental theorem~\cite{Weyl} gives exactly one additional line,
\[
   \bigwedge\nolimits^{21} T(S) \ \subset\ H^{42}(S^{21},\Q).
\]
A reflection of \(T(S)\) fixes every Hodge class pulled back from a smaller
power and negates this line. We construct a cycle of codimension \(21\)
representing a generator. To pass to products of different surfaces
we must also realize the Hodge morphisms between their transcendental
spaces, including those between isogenous fibres.

We work with the following two pencils over
\(B=\PP^1_{\Q}\setminus\{0,1,\infty\}\).
\begin{align}
 S(t)\colon\quad -x_1^4+x_1^3x_2+x_2^3x_3+x_3^3w
      &=\left(\frac{27}{256}\right)^7 t w^4
           &&\text{in }\PP^3, \label{eq:S}\\
 X(u)\colon\quad -x_1^3+\sum_{i=1}^{4}x_i^2x_{i+1}+x_5^2w
      &=\left(\frac{4}{27}\right)^{11} u w^3
           &&\text{in }\PP^5. \label{eq:X}
\end{align}
The constants put the two finite singular fibres at \(0\) and \(1\).
We fix an embedding \(\bQ\hookrightarrow\C\). Parameters refer to the displayed
equations, with no identification by projective changes of coordinates.

For \(Y=S\) or \(X\) of dimension \(r\), write
\[
 V_Y(t)=H^r_{\pr}(Y(t),\Q)(r/2)
\]
for its \emph{normalized primitive space}. The twist gives this
space weight zero. We call a generator of \(\det V_Y(t)\) an
\emph{orientation}. The two ranks are \(21\) and \(22\), respectively.
We denote the corresponding \'etale local system by \(V_{Y,\ell}\).

\subsection{Products of bounded-degree fibres}
For \(b\geq 1\) put \(B_{\le b}=\{t\in B(\bQ):[\Q(t):\Q]\le b\}\).
We use rational coefficients for Chow groups and Hodge classes.
For a number field \(K\), or more generally a finitely generated
subfield of \(\C\), the Tate conjecture for \(Y/K\) means surjectivity, for
every codimension \(a\), of
\begin{equation}\label{eq:tate}
 \CH^a(Y)\otimes_{\Q}\Q_\ell
 \longrightarrow
 H^{2a}_{\et}(Y_{\overline K},\Q_\ell(a))^{G_K},
 \qquad G_K=\Gal(\overline K/K).
\end{equation}
Semisimplicity means that \(G_K\) acts semisimply on each
\(H^i_{\et}(Y_{\overline K},\Q_\ell)\).

\begin{mainthm}\label{thm:bounded}
For every integer \(b\ge1\) there is a finite set \(E_b\subset B_{\le b}\)
common to both pencils. Write \(U_b=B_{\le b}\setminus E_b\).
\begin{enumerate}
\item Each \(S(t)\), \(t\in U_b\), has geometric Picard number one and
full special orthogonal Hodge group on \(V_S(t)=T(S(t))(1)\).
Every finite product of these surfaces, with repetitions allowed,
satisfies the Hodge conjecture.
It satisfies the Tate conjecture and semisimplicity for every prime \(\ell\)
over every number field containing the parameters.
\item For every \(u\in U_b\) the Hodge group on \(V_X(u)\) is the full
special orthogonal group. The conclusions of \textup{(i)} about cycles
and semisimplicity hold on adjoining arbitrary powers of one such \(X(u)\).
One may adjoin several such fourfolds provided that for every pair
of distinct cubic parameters \(u,v\) used, the elements
\begin{equation}\label{eq:distinct}
      3u(1-u),\qquad 3v(1-v)
\end{equation}
have distinct images in \(\Q(u,v)^\times/\Q(u,v)^{\times2}\).
On each of these fourfolds the rational Hodge classes of degree four
are spanned by the square of the hyperplane class.
\item In \textup{(i)} and \textup{(ii)} the Hodge and Tate conjectures
and semisimplicity continue to hold if one includes Hilbert schemes of points
on the surfaces and Fano varieties of lines on the fourfolds.
\end{enumerate}
\end{mainthm}

On a curve a very general assertion can exclude every algebraic
point. Theorem~\ref{thm:bounded} leaves only finitely many exceptions
in each bounded degree, uniformly in the number of factors and in
\(\ell\). The exceptional set is ineffective. In particular, the proof
does not identify a specific rational parameter of Picard number one.
Corollary~\ref{cor:trans} allows arbitrary transcendental quartic
parameters alongside the algebraic ones.

Condition~\eqref{eq:distinct} is sufficient but not necessary. It is
tested over the field of each pair, even if the product is considered
over a larger field. For example, take \(u=3/(3+s^2)\) and
\(v=3/(3+(s')^2)\) with positive integers \(s\equiv1\) and
\(s'\equiv2\pmod 5\). Both square classes are trivial, yet the reductions
have \(781\) and \(806\) points over \(\F_5\). This suffices to separate
the two fourfolds whenever \(u,v\in U_b\)
(Corollary~\ref{cor:frob} and Example~\ref{ex:five}).
Even the pair \(X(u),X(1-u)\) can be used together with the other
four transforms permuting \(0,1,\infty\), outside a finite set for each
degree bound (Proposition~\ref{prop:orbit}).

\subsection{Determinants of the primitive motives}
Write \(\LL\) for the Lefschetz motive, with realization \(\Q(-1)\).
For an invertible function \(f\) on \(B\), let \(\Sign(f)\) be the
anti-invariant summand of the relative motive of \(y^2=f\).
Its realization is the rank-one local system associated with the
quadratic character of \(f\). Denote the primitive middle Chow motives
of the two families by \(M_S\) and \(M_X\), with \(t\) the coordinate on \(B\).

\begin{mainthm}\label{thm:det}
Every smooth member of either pencil has finite-dimensional Chow
motive in the sense of Kimura. Over \(B\) the relative Chow motives
with rational coefficients satisfy
\begin{align*}
 \bigwedge\nolimits^{22} M_S&=0,
 &\bigwedge\nolimits^{21} M_S&\simeq \LL^{21}\otimes\Sign(1-t),\\
 \bigwedge\nolimits^{23} M_X&=0,
 &\bigwedge\nolimits^{22} M_X&\simeq \LL^{44}\otimes\Sign(3t(1-t)).
\end{align*}
\end{mainthm}

Theorem~\ref{thm:det} holds over all of \(B\). Write
\(\delta_S(t)=1-t\) and \(\delta_X(t)=3t(1-t)\).
Over a field \(K\) of characteristic zero containing \(t\), the
orientation is represented by a cycle over \(K(\sqrt{\delta_Y(t)})\).
For a quartic in Theorem~\ref{thm:bounded} this gives a precise
distinction on the twenty-first power. If \(1-t\) is nonsquare in the
number field \(K\), passage to \(K(\sqrt{1-t})\) adds exactly one
line to the space of Tate classes, in codimension \(21\).
Corollary~\ref{cor:ring} describes the resulting rings on all powers.

\subsection{Rational parameters}
The naive height of a reduced fraction \(s=a/n\), \(n>0\), is
\(\mathrm{ht}(s)=\max(|a|,n)\). Density in \(\Q\) or in \(\Q_{>0}\)
refers to the limiting proportion among elements of the indicated
set of height at most \(R\) as \(R\to\infty\).

\begin{mainthm}\label{thm:density}
There is a set \(\Omega\subset B(\Q)\) of density one such that
the Hodge and Tate conjectures and semisimplicity in
Theorem~\ref{thm:bounded} hold for all finite products of
\[
                   S(t),\ X(u),\qquad t,u\in\Omega ,
\]
with arbitrary repetitions. The joint Hodge group on the normalized
primitive spaces is the product of the special orthogonal groups, one
factor for each distinct member. For every prime \(\ell\), its scalar extension to
\(\Q_\ell\) is the identity component of the Zariski closure of the
Galois image on the corresponding direct sum.

Simultaneously, for each squarefree integer \(D\) of either sign, one can
choose a set \(\Omega_D\subset\Q_{>0}\) of density one and include
in this same assertion all members
\begin{equation}\label{eq:prescribed}
       S(1-Ds^2),\qquad X\left(\frac{3}{3+Ds^2}\right),
                                 \qquad s\in\Omega_D .
\end{equation}
For each pencil the parameter sets so obtained for distinct \(D\)
are pairwise disjoint and disjoint from \(\Omega\).
\end{mainthm}

These changes of parameter prescribe both characters at once, since
\[
 \delta_S(1-Ds^2)=Ds^2,\qquad
 \delta_X\left(\frac{3}{3+Ds^2}\right)=D\left(\frac{3s}{3+Ds^2}\right)^2.
\]
Both orientations are thus defined over \(\Q(\sqrt D)\).
The sets in Theorem~\ref{thm:density} are chosen before the product.
A density-one assertion for tuples of each fixed length would still
allow exceptional pairs inside every large set of parameters.
We separate the fibres by the orders of projective inertia, that is,
the orders of the images of the inertia groups in
\(\mathrm{PGL}(V_{Y,\ell})\).

For instance, take two surfaces in \eqref{eq:prescribed} with
\(D=2,3\) and a fourfold with \(D=6\). The product of their
orientations gives a cycle over \(\Q\) of codimension \(86\) on the
product of their respective powers \(21,21,22\). For every prime
\(\ell\) its class lies outside the algebra generated by Galois-fixed
classes pulled back from products omitting at least one coordinate
(Corollary~\ref{cor:relations}).

\newpage
\subsection{Chow representatives over the ground field}
For a product \(Z\) over a subfield of \(\C\) write
\[
 \Hdg^*(Z)=\bigoplus_a \Hom_{\rm HS}(\Q(0),H^{2a}(Z(\C),\Q)(a))
\]
for its ring of rational Hodge classes. A compatible system of
representatives consists of sections of \(\CH^*(Z)\to\Hdg^*(Z)\) as
graded \(\Q\)-algebras, commuting with pullback and pushforward by
coordinate projections, permutations and diagonals. Thus relations
among the chosen representatives hold modulo rational equivalence.

\begin{mainthm}\label{thm:split}
\begin{enumerate}
\item Outside a finite set of integers \(m\ge2\), the surfaces
\(S(1-m^2)\) have geometric Picard number one. There is a single
compatible system of representatives over \(\Q\) for all finite
products of these surfaces.
\item For primes \(p\ge5\) put
\begin{equation}\label{eq:prime}
                t_p=\frac{12p^2}{(p^2+3)^2}.
\end{equation}
After omitting finitely many primes, the K3 surfaces \(S(t_p)\)
have geometric Picard number one and are pairwise non-isogenous.
For any finite set of distinct members drawn from
\(\{S(t_p),X(t_p)\}_p\), the joint Hodge group on their normalized
primitive spaces is the product of the special orthogonal groups.
For every \(\ell\) its extension to \(\Q_\ell\) is the full Zariski
closure of the Galois image over \(\Q\).

All mixed products of these members admit compatible representatives
over \(\Q\). Their images are generated by hyperplane classes,
diagonals between copies of the same member and the determinant
cycles in the alternating primitive summands of Theorem~\ref{thm:det},
pulled back to the relevant factors.
After extension to \(\Q_\ell\) the cycle class map identifies these
subrings with the rings of Tate classes over \(\Q\).
\end{enumerate}
Repetitions are allowed in both parts.
\end{mainthm}

Both determinant characters are trivial at the parameters
\eqref{eq:prime}. Although condition~\eqref{eq:distinct} now fails for every
pair of fourfolds, inertia at the larger of the two indexing primes
distinguishes their primitive cohomologies.

\subsection{Strategy of proof}
The exponent vectors of each equation have a unique affine relation up to scale.
Two further features make these pencils useful. The monomial map
on the torus has trivial kernel, and the resulting hypergeometric
system has the full primitive rank. Thus the graph of the identity
on the common open hypersurface transports the determinant
cycle of \cite[Theorem~16.1]{DW} to the required power of the original
hypersurface. Finite-dimensionality from \cite[Proposition~10.1]{DW}
then allows us to lift the resulting isomorphism to Chow motives
and descend it to \(B\) (Sections~\ref{sec:geometry} and~\ref{sec:relative}).

In Section~\ref{sec:products} we apply Cadoret--Tamagawa at one prime
and Commelin's theorem on direct sums to determine the individual
groups and compare the joint groups. The two Lie types \(B_{10}\)
and \(D_{11}\) cannot be identified. In rank \(21\) a similarity
between fibres can be rescaled to an isometry, so Buskin's theorem
gives an algebraic correspondence. In rank \(22\) a similarity
forces the two determinant characters to agree. Once these possible
identifications are accounted for, invariant theory expresses the
classes in terms of the hyperplane classes, diagonals, determinants
and correspondences between fibres.

Section~\ref{sec:sieve} proves the density assertion and computes
the inertia orders used in Theorem~\ref{thm:split}.
Sections~\ref{sec:descent} and~\ref{sec:ring} determine the minimal
field of definition of representatives and prove Theorem~\ref{thm:split}.
Section~\ref{sec:associated} treats the Hilbert schemes and Fano varieties.

\subsection{Relation to earlier work}
Terasoma \cite{Terasoma} proved the existence of quartic surfaces over
\(\Q\) of geometric Picard number one. Ellenberg \cite{Ellenberg}
treated arbitrary even polarization degrees over number fields, and
van Luijk \cite{vanLuijk} gave explicit quartics over \(\Q\).
In our pencil the same finite exceptional set in each bounded degree
works both for Picard number one and for the Hodge and Tate conjectures
on all products of the remaining quartics.

The role of the Picard number is particularly visible in the
determinant. For a K3 surface with totally real endomorphism field,
Varesco \cite[Theorem~2.16 in the arXiv version]{Varesco} describes the extra generators
on powers in terms of the determinant over that field. The following
comparison records the dimensions of the underlying rational
transcendental spaces at very general points.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Family of K3 surfaces & \(\rho\) & \(\dim_{\Q} T(S)\)\\
\midrule
Classical Dwork quartics \cite[\S5.1]{CDKL} & \(19\) & \(3\)\\
Families of Varesco and Floccari \cite{Varesco,Floccari} & \(16\) & \(6\)\\
Quartics \eqref{eq:S} & \(1\) & \(21\)\\
\bottomrule
\end{tabular}
\end{center}
On the classical pencil the diagonal symmetries already account for
eighteen divisor classes in addition to the polarization.
The middle row refers to the four-dimensional families in
\cite[Theorem~0.2]{Varesco} and \cite[Theorem~5.10]{Floccari}.
Varesco's criterion assumes the algebraicity of the Kuga--Satake
correspondence and applies, in particular, to double planes branched
along six lines. Floccari proves the Hodge conjecture for all powers
of the K3 surfaces associated with varieties of generalized Kummer type.
His lattice criterion \cite[Theorem~5.11]{Floccari} requires an
embedding of \(T(S)\) into a quadratic space of signature \((3,4)\).
Since \(T(S)\) has signature \((2,20-\rho(S))\), this forces
\(\rho(S)\ge16\).
For other families with finite-dimensional Chow motive see \cite{BL,ABLP}.

To see why the determinant problem in \eqref{eq:S} is the same as for
a very general quartic, consider the family of all smooth quartics.
The locus of nonzero trace-free Hodge endomorphisms of primitive
cohomology is a countable union of closed algebraic subsets by
Cattani--Deligne--Kaplan \cite[Theorem~1.1]{CDK}, applied to the
integral trace-free endomorphism variation. Each subset is proper
by Lemma~\ref{lem:ct}, which provides fibres with only scalar
endomorphisms. At a very general point the primitive Hodge structure
is therefore simple by polarizability and has endomorphism field
\(\Q\). Zarhin's theorem~\cite{Zarhin} gives the full
special orthogonal group. The construction of the cycle itself uses the special
monomials of \eqref{eq:S}.

For cubic fourfolds, Zucker \cite{Zucker} proved the rational Hodge
conjecture for every smooth member of the full family in 1977.
The passage to powers introduces the determinant in
\(H^{88}(X^{22},\Q)\). For the fibres of \eqref{eq:X} in
Theorem~\ref{thm:bounded}, its class cannot be generated from smaller
powers, by the same reflection argument as in rank \(21\).
Our construction is specific to the two pencils. The corresponding
determinant problems over the full moduli spaces remain separate
questions.

\section{The two primitive local systems}\label{sec:geometry}

For a hypersurface \(Y(t)\) of dimension \(r\) and degree \(d\), set \(j=r+1\) and \(e=d-1\).
Thus \((r,d)=(2,4)\) or \((4,3)\).
Write \(H\) for the hyperplane class on a fibre. In \(H^r(Y(t),\Q)(r/2)\)
the orthogonal complement of \(H^{r/2}\) is \(V_Y(t)\).
The twist makes the intersection pairing invariant under the full
arithmetic fundamental group. In both pencils set
\[
 c_0=-1,\qquad c_{i+1}=\frac{(-e)^e}{d^d c_i^e}.
\]
Then \(c_1=e^e/d^d\) and \(c_j\) is the coefficient of \(t w^d\)
on the right of the equation of \(Y(t)\), using \(t\) also for \(u\).

\subsection{Smoothness and the arithmetic determinant}
The geometric monodromy of the determinant determines its square
class only up to a factor in \(\Q^\times\). That factor affects
the field of definition of an orientation.

\begin{proposition}\label{det:characters}
The smooth fibres of each pencil are precisely those over \(B\).
For every prime \(\ell\) the determinant of \(V_{Y,\ell}\) is the
quadratic character of \(\Q(t)(\sqrt{\delta_Y(t)})/\Q(t)\), where
\[
          \delta_S(t)=1-t,\qquad \delta_X(t)=3t(1-t).
\]
\end{proposition}
\begin{proof}
For \(m\ge 1\) put
\[
 F_m(a,\lambda)=a x_1^d+\sum_{i=1}^{m-1}x_i^{e}x_{i+1}+\lambda x_m^d,
 \qquad R_m(a,\lambda)=\operatorname{Res}(\nabla F_m(a,\lambda)).
\]
The resultant is normalized to be one on the coordinate powers in order.
Write \(Q_m=R_m(0,\lambda)\) and \(Q_0=1\), so \(R_1(a,\lambda)=d(a+\lambda)\).
For \(m\ge 2\) and \(a\ne0\),
\begin{equation}
 R_m(a,\lambda)=Q_{m-1}^{e-1}(da)^{e^{m-1}}
                 R_{m-1}\left(\frac1d\left(\frac{-e}{da}\right)^e,\lambda\right).
 \label{eq:rec}
\end{equation}
The first partial derivative is \(x_1^{e-1}(da x_1+e x_2)\).
The factor \(x_1\) gives \(Q_{m-1}\) by elimination. For the linear
factor substitute \(x_1=-e x_2/(da)\). The other partial derivatives
restrict to the gradient of the substituted form, since the first
partial vanishes there. The scalar factor is given by the degree
of the resultant in its first equation.

At \(a=0\) the linear factor is \(e x_2\). Eliminating \(x_2\) leaves
\(x_1^e\) as the first remaining equation and the gradient of the
tail on \(x_3,\ldots,x_m\) as the others. Thus
\[
 Q_m=(-e)^{e^{m-1}}Q_{m-1}^{e-1}Q_{m-2}^{e}.
\]
The sign comes from exchanging the first two variables after
factoring the first equation. The formula includes \(m=2\) with empty
tail. In particular \(Q_m\) is a nonzero monomial in \(\lambda\) for \(m>0\).
Starting at \(a=-1\), the successive first arguments in \eqref{eq:rec} are
\(c_1,\ldots,c_j\). The only possible zeros of \(R_{j+1}(-1,\lambda)\) are
\(0\) and \(-c_j\), and both occur. Hence the pencil is smooth exactly
for finite \(t\ne0,1\) after setting \(\lambda=-c_j t\). At infinity the equation is \(w^d=0\).

Write \(\equiv\) for equality modulo squares in \(\Q(t)^\times\),
with \(\lambda=-c_jt\). For the quartic, \(e=3\). The factor
\(Q_{m-1}^{e-1}\) in \eqref{eq:rec} is a square and
\((da)^{3^{m-1}}\equiv da\). Since \(c_2=-c_1^{-2}\) and \(c_3=c_1^7\),
\[
 R_4(-1,\lambda)\equiv(-d)(dc_1)(dc_2)d(c_3+\lambda)
       \equiv -c_1c_2c_3(1-t)\equiv1-t.
\]
For the cubic, \(e=2\). When \(m\ge2\), the powers of \(-e\) and
\(Q_{m-2}\) in the recurrence for \(Q_m\) are even. Thus
\(Q_m\equiv Q_{m-1}\equiv 3\lambda\). The exponent of \(da\)
in \eqref{eq:rec} is also even, so the five steps give
\[
 R_6(-1,\lambda)\equiv (3\lambda)^5\,3(c_5+\lambda)
        \equiv(-c_5t)c_5(1-t)\equiv -t(1-t).
\]
Saito's formula \cite[Theorem~3.5]{Saito} represents the determinant of
\(H^r_{\et}(Y_{\overline{\Q(t)}},\Q_\ell(r/2))\) by
\[
  \varepsilon(r,d)\,d^{-(e^{r+2}-1)/d}\,R_{r+2}(-1,-c_jt).
\]
The sign for even \(d\) is \((-1)^{(d/2)((r+2)/2)}\), and for
odd \(d\) it is \((-1)^{(d-1)/2}\). Thus the two multipliers are
\(4^{-20}\) and \(-3^{-21}\). After the twist, the ambient line \(\Q_\ell H^{r/2}\) is fixed.
This proves the assertion over \(\Q(t)\), hence on the normal base \(B\).
\end{proof}

\subsection{The torus and the primitive summand}
We need an identification by algebraic correspondences since the
determinant cycle of \cite{DW} lives on a different projective model.
Put \(N=\dim V_Y(t)\).

\begin{proposition}\label{prop:geom}
The geometric monodromy group of \(V_Y\), in the sense of Zariski
closure, is the full orthogonal group. The local monodromies at
\(0,1,\infty\) have finite order. The ranks are \(N=21\) for \(S\)
and \(N=22\) for \(X\). On the generic fibre after base change along any embedding \(\Q(t)\hookrightarrow\C\),
\(\det V_Y\) is generated by an algebraic cycle and the Chow motive
of the fibre is finite-dimensional.
\end{proposition}

\begin{proof}
With the \(z_i\) in the order of the monomials, write
\[
 z=(-x_1^d,x_1^e x_2,\ldots,x_{j-1}^e x_j,x_j^e w,-c_jtw^d).
\]
The exponent vectors satisfy the respective affine relations
\[
 \gamma_S=(27,-36,12,-4,1),\qquad
 \gamma_X=(32,-48,24,-12,6,-3,1).
\]
To verify that these give all the relations, restrict to \(w=1\)
and divide the monomials by the last one, omitting their scalar
coefficients. The kernel of this map of tori satisfies
\(x_1^d=1,\ x_{i+1}=x_i^{-e}\) for \(1\leq i<j\), and \(x_j^e=1\).
Hence \(x_1^{e^j}=x_1^d=1\). Since \(\gcd(d,e)=1\), this forces
\(x_1=1\) and then \(x_i=1\) for every \(i\). Thus the monomial
map identifies the source torus with its image. The image has
codimension one. This gives uniqueness up to scale, and the last
entry shows that the relation is primitive.
In particular \cite[Proposition~10.1]{DW} applies to every smooth
complex fibre. In these two cases every coefficient of the relation
is nonzero, so every proper subset of the configuration is affinely
independent.

The product \(\prod_i z_i^{\gamma_i}=(-1)^{\gamma_1+1}c_jt\)
contains the signs of the first and last monomials. Direct substitution
gives \(\prod_i\gamma_i^{\gamma_i}=c_3\) for \(S\) and \(-c_5\)
for \(X\). Thus the parameter in \cite[(14.1)]{DW} is \(t\).
Restoring the coefficients identifies the open part \(U(t)\) of the
hypersurface in the projective torus with
\begin{equation}\label{eq:torus}
 \left\{[z_1:\dots:z_{j+2}]\ \middle|\
  z_i\ne0,\quad \sum_i z_i=0,\quad
  \prod_i z_i^{\gamma_i}=t\prod_i\gamma_i^{\gamma_i}\right\}.
\end{equation}

Let \(\mu_a\) be the group of \(a\)-th roots of unity and
\(\mu_\infty=\bigcup_{a\ge1}\mu_a\). Set
\[
 \Lambda_0=\{1\},\qquad
 \Lambda_i=\mu_{e^i}\setminus\mu_{e^{i-1}}\quad(i>0).
\]
Juxtaposition of subsets of \(\mu_\infty\) denotes their setwise product.
Each relation vector \(\gamma\) has sum zero and contains no opposite pair. By \cite[Lemma~13.1, (13.1) and Proposition~14.1
with its proof]{DW}, the weight-\(r\) part \(W_rH^r(U(t),\Q)\)
is realized by a summand \(P_\gamma\) on a smooth projective
toroidal compactification. Its local system is absolutely irreducible.
The eigenvalues at zero and those of inverse monodromy at infinity
are respectively
\begin{align}
 \alpha&=\Lambda_0\sqcup\bigsqcup_{\substack{1\le i\le j\\i\ {\rm odd}}}\Lambda_i,
 &
 \beta&=(\mu_d\setminus\{1\})
       \left(\bigsqcup_{\substack{0\le i< j\\i\ {\rm even}}}\Lambda_i\right).
 \label{eq:spectra}
\end{align}
For each \(i\) place \(\mu_{|\gamma_i|}\) in the first list if
\(\gamma_i>0\) and in the second if \(\gamma_i<0\), keeping
multiplicities. Cancel the common entries.
The negative entries have absolute values \(d e^i\) with \(i\) even,
and \(\mu_{d e^i}=\mu_d\mu_{e^i}\) with unique factorization.
This gives \eqref{eq:spectra}. Each eigenvalue occurs once.
For the quartic the two lists have lengths \(1+2+18=21\) and
\(3(1+6)=21\). For the cubic their lengths are \(1+1+4+16=22\)
and \(2(1+2+8)=22\).

Weak Lefschetz and the Euler characteristic of a smooth hypersurface
give
\[
 N=\frac{e^{r+2}+e}{d}.
\]
Its Euler characteristic is \(d\) times the coefficient of
\(z^r\) in \((1+z)^{r+2}/(1+dz)\), and the ambient cohomology
contributes \(r+1\). Thus the ranks just computed exhaust the
primitive cohomology. Restriction from any smooth projective
compactification has image \(W_rH^r(U(t))\) by the weight filtration
\cite{Deligne}. On \(Y(t)\) the middle hyperplane power restricts
to zero because \(w\) trivializes the hyperplane bundle on \(U(t)\).
Consequently restriction induces an isomorphism on \(H^r_{\pr}(Y(t))\).

Take the closure of the graph of the identity on \(U(t)\) between
the two compactifications. Pullback to a resolution of the graph
and pushforward to \(Y(t)\) restrict to the identity on \(U(t)\).
After projection to primitive cohomology this correspondence therefore
induces an isomorphism \(P_\gamma\to H^r_{\pr}(Y(t))\). The correspondence
can be formed over a dense open of \(B\), which suffices for
monodromy since the fundamental group of that open surjects onto
the fundamental group of \(B\).

The Hodge numbers of \(V_Y\) in types \((1,-1),(0,0),(-1,1)\)
are \(1,N-2,1\), by adjunction for the quartic and the residue
description for the cubic \cite{Griffiths}. Thus the invariant
real form is indefinite. A finite monodromy group would also preserve a
positive definite form, contradicting absolute irreducibility.
The two spectra are Galois-stable. A common rotation by \(\zeta\)
would preserve the quotient of reciprocal polynomials
\(\prod_i(1-z^{|\gamma_i|})^{\operatorname{sgn}(\gamma_i)}\)
under \(z\mapsto\zeta z\). Its linear coefficient is \(-1\), so \(\zeta=1\).
The classification of Beukers and Heckman
\cite{BH}, in the form of \cite[Lemma~15.1]{DW}, gives full orthogonal
monodromy in this infinite orthogonal case. Local monodromy at one is
a reflection. The simple spectra of roots of unity at zero and infinity
give finite-order monodromy there.

Finally \cite[Theorem~16.1]{DW} gives an algebraic generator of
the top exterior power of \(P_\gamma\) after finite base change.
The \(N\)-fold external product of the graph correspondence,
followed by the primitive and alternating projectors, carries it
to a nonzero generator for \(Y(t)\). If generators
are given with coefficients in a number field, a rational component
in a basis of that field has nonzero image on the rational line.
\end{proof}

\begin{remark}\label{rem:flag}
The determinant cycle in \cite[Theorem~16.1]{DW} comes from chains
of \(N\) successive elementary modifications at \(t\).
When the composite is scalar, the intermediate choices form a complete
flag in an \(N\)-dimensional space. In the local model the flag variety
\(\mathcal F\) is the zero section of its cotangent bundle.
Its normal bundle is therefore \(T^*\mathcal F\). For
\(f=\dim\mathcal F=N(N-1)/2\), the pairing with the dual coefficient is,
up to normalization, the self-intersection number
\[
     \int_{\mathcal F}c_f(T^*\mathcal F)=(-1)^f N!
       =\begin{cases}
         21! &\text{for the quartic},\\
        -22! &\text{for the cubic}.
       \end{cases}
\]
The equality uses the \(N!\) Schubert cells of \(\mathcal F\).
The comparison in the cited theorem carries this nonzero pairing
to the projective model. Proposition~\ref{prop:geom} identifies its
determinant line with that of the hypersurface.
\end{remark}

\section{The determinant in relative Chow motives}\label{sec:relative}

We use contravariant Chow motives, so \(h(\PP^1)=\one\oplus\LL\).
All products of families in this section are over \(B\). Write
\(\mathcal Y\to B\) for either pencil and \(H\) also for the relative
hyperplane class. The ambient projectors on \(h(\mathcal Y/B)\) are
\[
         p_a=d^{-1}H^{r-a}\times_B H^a,\qquad 0\leq a\leq r .
\]
They are orthogonal idempotents. In the middle factor of a composition,
\(H^r\) integrates to \(d\) and all other powers integrate to zero
since \(\CH^{>0}(B)=0\). The complementary projector
\(p=\Delta_{\mathcal Y/B}-\sum_a p_a\) is self-transpose.
It defines \(M_Y\) of Theorem~\ref{thm:det}. Write
\[
 P=M_Y\otimes\LL^{-r/2},\qquad \mathcal D=\bigwedge\nolimits^N P,\qquad
 \Alt_m=\frac1{m!}\sum_{\sigma\in\mathfrak S_m}
               \operatorname{sgn}(\sigma)\,\sigma .
\]
Here exterior powers are images of \(\Alt_m\). The pairing on \(P\)
is symmetric and perfect, and its tensor power restricts to a perfect
pairing on \(\mathcal D\) because \(\Alt_N\) is self-transpose.

\begin{lemma}\label{lem:extend}
Over a smooth integral curve \(C\), the composition of two relative
Chow correspondences between smooth projective \(C\)-schemes, each
zero at the generic point, is zero. Consequently restriction to the
generic point detects zero objects, and every generic isomorphism
of relative Chow motives extends to an isomorphism.
\end{lemma}
\begin{proof}
By localization each correspondence is a sum of pushforwards from
closed fibres. In the triple product used for composition, the two
pullbacks are again supported on such fibres. Distinct fibres are
disjoint. For classes supported on the same fibre, the
self-intersection formula \cite[\S6.3]{Fulton} inserts the first
Chern class of a line pulled back from \(\Spec k(t)\), namely the
normal line of \(t\) in \(C\). This class vanishes. Taking projectors,
twists and direct sums preserves the assertion.

A generically zero identity is now zero. For the last assertion,
extend an isomorphism and its inverse by closure of cycles followed
by the given projectors. Each composite has the form \(1+n\)
with \(n^2=0\), hence is invertible. The first extension has both
a left and a right inverse and is an isomorphism.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:det}]
Let \(\kappa=\Q(B)=\Q(t)\) and fix an embedding \(\kappa\hookrightarrow\C\).
By Proposition~\ref{prop:geom}, the resulting complex generic fibre has
finite-dimensional Chow motive. In Kimura's terminology this means that
the motive splits into a part with a vanishing exterior power and a part
with a vanishing symmetric power. Such motives are closed under summands,
tensor products and duals. Their homologically trivial endomorphisms
are nilpotent \cite{Kimura}.

The realization of \(P\) is even and of dimension \(N\). Thus
\(\Alt_{N+1}\) on \(P^{\otimes(N+1)}\) is a homologically trivial
idempotent and vanishes. On \(\mathcal D\) choose a cycle with nonzero
realization, projected to the summand, giving \(\omega:\one\to \mathcal D\).
The scalar \(\nu=\omega^t \omega\) is nonzero by the perfect pairing on the
one-dimensional realization. The complementary idempotent
\(1-\nu^{-1}\omega \omega^t\) on \(\mathcal D\) is homologically trivial, so it too vanishes.
This proves over \(\C\) that
\begin{equation}\label{eq:top}
            \bigwedge\nolimits^{N+1}P=0,\qquad \mathcal D\simeq\one .
\end{equation}

These identities hold over a finite Galois extension \(L_\eta/\kappa\).
Spread out the correspondences, their inverses and the rational
equivalences expressing the identities over an integral scheme of
finite type over \(\kappa\). On a smooth open where the equalities hold,
specialize to a closed point and take a Galois closure. Enlarge
\(L_\eta\) if necessary to split \(\Sign(\delta_Y)\).

By \eqref{eq:top}, the space \(\Hom(\one,\mathcal D_{L_\eta})\) has
dimension one over \(\Q\). Its realization is injective, as one sees
by composing with the inverse isomorphism in \eqref{eq:top}.
Consequently the Galois character on this space of Chow correspondences
is the determinant character of \(V_{Y,\ell}\) from
Proposition~\ref{det:characters}. The two lines
\(\Hom(\one,\Sign(\delta_Y)_{L_\eta})\) and
\(\Hom(\one,\mathcal D_{L_\eta})\) have the same character.
Matching generators gives a Galois-invariant isomorphism of the
two motives, with invariant inverse.

For rational Chow groups, restriction and transfer identify the
group over \(\kappa\) with the Galois invariants over \(L_\eta\).
Hence \(\mathcal D_\kappa\simeq\Sign(\delta_Y)_\kappa\), and
\(\bigwedge^{N+1}P_\kappa=0\) as well.

Lemma~\ref{lem:extend} gives both assertions over \(B\). Untwisting
contributes \(\LL^{Nr/2}\) to the determinant. Pullback to any
smooth fibre gives the asserted vanishing on its primitive summand.
All other summands are powers of \(\LL\), so the entire motive is
finite-dimensional.
\end{proof}

\begin{remark}\label{rem:sign}
For a fibre over a field \(K\) of characteristic zero, a generator
\(\omega_Y\) of the normalized determinant motive can now be chosen over
\(K(\sqrt{\delta_Y})\). It transforms by the quadratic character
already in the Chow group. If \(\nu_Y=\omega_Y^t \omega_Y\), then on \(P^{\otimes N}\)
\begin{equation}\label{eq:two}
                   \omega_Y \omega_Y^t=\nu_Y\Alt_N .
\end{equation}
In particular a pair of determinant tensors reduces to a signed sum
of products of pairings in the Chow category itself.
\end{remark}

\section{Bounded degree and products of different fibres}\label{sec:products}

\subsection{The group of a single fibre}
For a rational Hodge structure \(V\) of weight zero let \(\MT(V)\)
denote its Mumford--Tate group. This is also its Hodge group, since
the weight homomorphism is trivial. For a finite list of fibres over
a finitely generated subfield \(K\subset\C\), put \(V=\bigoplus_i V_i\), where
\(V_i\) is the normalized primitive space of the \(i\)-th fibre.
Write \(G_\ell(V)\) for the Zariski closure of the image of \(G_K\)
on the corresponding direct sum in \'etale cohomology. Under Betti--\'etale
comparison the Mumford--Tate conjecture for \(V\) reads
\begin{equation}\label{eq:mt}
                 G_\ell(V)^\circ=\MT(V)_{\Q_\ell}.
\end{equation}
For a single K3 surface or cubic fourfold over a number field, see
Tankeev \cite{Tankeev} and Andr\'e \cite[Theorem~1.6.1]{Andre}
for the Mumford--Tate conjecture. Over finitely generated subfields
of \(\C\), both motives belong to the category of abelian Andr\'e
motives satisfying that conjecture \cite[Remark~10.4(iii),(iv)]{Commelin}.
Commelin's Theorem~10.3 makes this a Tannakian subcategory.
Applying it to the direct sum of the primitive summands with their
Tate twists gives \eqref{eq:mt}. The connected group on the left is
unchanged by finitely generated extensions of \(K\) inside \(\C\)
\cite[Remark~4.10(ii)]{Commelin}.

\begin{lemma}\label{lem:ct}
For every \(b\) there is a finite \(E_b\subset B_{\le b}\) such that
\(\MT(V_Y(t))=\SO(V_Y(t))\) for both pencils and every
\(t\in B_{\le b}\setminus E_b\).
\end{lemma}
\begin{proof}
Fix a prime \(\ell_0\). For each pencil choose an invariant
lattice in the \(\ell_0\)-adic local system. By comparison and
Proposition~\ref{prop:geom} the image of the geometric fundamental
group is Zariski dense in the orthogonal group. Its compact
\(\ell_0\)-adic Lie group has nonzero Lie algebra, since a compact
zero-dimensional \(\ell_0\)-adic Lie group is finite.
The Lie algebra is invariant under conjugation by the Zariski closure,
so it is a nonzero ideal of the absolutely simple orthogonal Lie
algebra. It is therefore the whole Lie algebra and is perfect.

This is the geometrically Lie perfect (GLP) hypothesis of
Cadoret--Tamagawa \cite[Theorem~1.1]{CT}. Except at finitely many
closed points of degree at most \(b\), the specialization image
is open in the arithmetic image. Its connected Zariski closure
is consequently the full special orthogonal group. By \eqref{eq:mt} at \(\ell_0\) the Hodge group is then full.
For \(E_b\) we take the union of the geometric points above the
exceptional closed points of the two pencils.
\end{proof}

For every fibre over \(U_b\) the primitive middle cohomology contains
no nonzero rational Hodge class. The Lefschetz \((1,1)\) theorem for \(S\) and the ambient line
\(\Q H^2\) for \(X\) now give the Picard number and degree-four
assertions of Theorem~\ref{thm:bounded}.

\subsection{When two factors can be related}
Suppose each member in a finite list of distinct fibres has full
special orthogonal Hodge group on its normalized primitive space.
We call two members \emph{linked} if there is a nonzero Hodge
morphism between these spaces.

\begin{lemma}\label{lem:graph}
Linkage is an equivalence relation. Within a class the primitive
spaces are Hodge isomorphic, and the space of morphisms between any
two of them has dimension one. After these identifications the joint
Mumford--Tate group is a product of special orthogonal groups acting
diagonally within each class. A surface is never linked to a fourfold.
\end{lemma}
\begin{proof}
The joint group is connected and projects onto each factor. Its
Lie algebra is semisimple since its radical maps into the radical
of each factor. Over \(\overline{\Q}\) precisely one simple ideal
maps onto each simple factor, as the images of the ideals commute
and are ideals. This gives a partition into diagonal blocks,
possibly with automorphisms on the individual factors. Types
\(B_{10}\) and \(D_{11}\) cannot be identified. In either type
all automorphisms preserve the isomorphism class of the vector
representation. In particular the diagram involution of \(D_{11}\)
exchanges the two spin nodes and fixes the vector node.

Thus the intertwiner space over \(\overline{\Q}\) has dimension
one within a block and zero otherwise. This is a kernel of rational
linear equations, so the dimensions hold over \(\Q\).
An intertwiner is a Hodge morphism by the definition of the joint
Mumford--Tate group. Each nonzero one is invertible and is a
similitude by uniqueness of the invariant bilinear form up to scalar.
Upon identifying the spaces, the group is contained in the indicated
product of diagonal groups and has its full dimension.
\end{proof}

\begin{proposition}\label{prop:links}
For linked members \(Y_1,Y_2\) over a finitely generated subfield \(K\subset\C\),
let \(\rho_{i,\ell}\) be the Galois representation on the \(\ell\)-adic realization of \(V_i\).
For every nonzero Hodge intertwiner \(\phi:V_1\to V_2\), its realization
satisfies
\begin{equation}\label{eq:link}
      \rho_{2,\ell}(g)\phi=\chi_\ell(g)\,\phi\rho_{1,\ell}(g)
                   \qquad(g\in G_K)
\end{equation}
for a character \(\chi_\ell:G_K\to\{\pm1\}\). In rank \(21\) the character is the product
of the two determinant characters and \(\phi\) is algebraic over
\(\overline K\). In rank \(22\) the two determinant characters coincide on
\(G_K\).
\end{proposition}
\begin{proof}
By \eqref{eq:mt}, \(\phi\) spans the intertwiner line for the connected
algebraic Galois group. Normality preserves this line under the
entire Galois image, giving \eqref{eq:link}. Since \(\phi\) is a
similitude and both representations are orthogonal, \(\chi_\ell^2=1\).
Taking determinants gives
\[
              \det\rho_{2,\ell}=\chi_\ell^N\det\rho_{1,\ell}.
\]
This proves both character assertions.

For two surfaces identify the underlying rational quadratic spaces by
parallel transport in the complex pencil. If \(c\in\Q^\times\) is
the multiplier of \(\phi\), then \(c^{21}\) is a rational square by
the determinant of the form. Thus \(c\) is a square. Rescaling \(\phi\)
gives a rational Hodge isometry. Extend it to \(H^2\) by matching
the degree-four polarizations. Buskin's theorem
\cite[Theorem~1.1]{Buskin} realizes the extended isometry by an
algebraic correspondence. Projection and rescaling give \(\phi\).
One may take the cycle over \(\overline K\) by spreading it out on the
fixed product over a smooth connected \(\overline K\)-variety and taking
a closed point. The cohomology class in a constant family is locally
constant, so this specialization preserves the class.
\end{proof}

For these quartics, linkage is equivalent to isogeny in Mukai's
sense \cite[Definitions~1.7--1.8]{Mukai}. The preceding construction
realizes an isometry of the full second cohomologies. Conversely,
an isogeny identifies the orthogonal complements of the
N\'eron--Severi lines, which here are precisely the primitive spaces.

For cubic fourfolds we may apply Proposition~\ref{prop:links} over
\(K_{uv}=\Q(u,v)\), before passing to the field of a larger product.
By Proposition~\ref{det:characters} this gives the sufficient
condition~\eqref{eq:distinct}. The following criterion also applies
when the determinant characters agree.

\begin{corollary}\label{cor:frob}
Let \(u,v\) be distinct algebraic cubic parameters with full special
orthogonal Hodge groups. The connected group on the sum of the
normalized primitive spaces is the full product if and only if
there is a place of common good reduction of \(K_{uv}\), with
residue field \(k\), such that
\[
 \big(\#X(u)(k)-\#\PP^4(k)\big)^2
 \ne
 \big(\#X(v)(k)-\#\PP^4(k)\big)^2.
\]
\end{corollary}
\begin{proof}
At a good place with residue characteristic different from \(\ell\),
the trace of geometric Frobenius on each normalized primitive space
is the corresponding point count difference divided by \((\#k)^2\),
by weak Lefschetz and the trace formula. If the connected group is
proper, Lemma~\ref{lem:graph} and Proposition~\ref{prop:links}
identify the representations up to a character of order dividing two. Their squared
traces agree. For a given place we can always choose \(\ell\) different
from its residue characteristic.

Conversely, on the product of the two special orthogonal groups
the difference of squared traces is a nonzero regular function.
The identity in one factor and the product of reflections in two
orthogonal nonisotropic vectors in the other have traces \(22\)
and \(18\). Thus the nonvanishing locus is a nonempty conjugation-invariant
open subset of the algebraic Galois group. By Chebotarev density the
union of the good Frobenius conjugacy classes is Zariski dense in
this group, so some good place belongs to this locus.
\end{proof}

\begin{example}\label{ex:five}
The cubic substitution in \eqref{eq:prescribed} for \(D=1\) gives
\[
           u=\frac{3}{3+s^2},\qquad v=\frac{3}{3+(s')^2}
\]
with \(s,s'\) positive integers. Both determinant characters are
trivial. If \(s\equiv1\) and \(s'\equiv2\pmod 5\), the two reductions
have \(781=\#\PP^4(\F_5)\) and \(806\) points, respectively.
The untwisted primitive traces are \(0\) and \(25\), so
Corollary~\ref{cor:frob} gives the full product for \(u,v\in U_b\).

To verify the counts, reduce the equations modulo \(5\).
The resultant computation in Proposition~\ref{det:characters}
gives good reduction. We have \(c_5\equiv3\), so \(c_5u\equiv1\)
and \(c_5v\equiv2\). For \(1\le j\le5\), write
\[
 g_j=-x_1^3+\sum_{i<j}x_i^2x_{i+1},\qquad f_j=g_j+x_j^2
\]
over \(\F_5\) and let \(N_j(c)\) denote the number of solutions of \(g_j=c\). Since cubing is bijective, \(N_1=1\). Splitting according as \(x_{j-1}\) vanishes or not gives
\[
             N_j=4\cdot 5^{j-2}+5N_{j-2}\quad(j\ge 2),
             \qquad N_0=\mathbf 1_{\{0\}}.
\]
Let \(\epsilon_j(c)=\# f_j^{-1}(c)-5^{j-1}\). For \(z=x_j\ne0\) we have
\(f_j=z^2+z^3 f_{j-1}(x_1/z,\ldots,x_{j-1}/z)\). Thus for \(j\ge2\)
\[
 \epsilon_j(c)=N_{j-1}(c)-5^{j-2}
             +\sum_{z\in\F_5^\times}\epsilon_{j-1}((c-z^2)/z^3).
\]
In the order \(c=0,1,2,3,4\) this gives
\[
 \epsilon_1=(1,0,1,-1,-1),\quad \epsilon_2=(-1,1,-2,0,2),
 \qquad \epsilon_{j+2}=5\epsilon_j\ (1\le j\le3).
\]
There are \((N_5(0)-1)/4=156\) points at infinity. Adding the affine
count gives \(781+\epsilon_5(c)\) for \(c=c_5u,c_5v\), as claimed.
\end{example}

\subsection{From invariant tensors to cycles}
\begin{proof}[Proof of Theorem~\ref{thm:bounded}\textup{(i),(ii)}]
Let \(K\) be a number field containing the parameters and use \(E_b\) from Lemma~\ref{lem:ct}. In any given product,
Lemma~\ref{lem:graph} and Proposition~\ref{prop:links} allow us
to choose one representative per linked class. All the other
primitive spaces in that class are identified with the representative
by algebraic correspondences. This step involves only K3 surfaces,
since distinct cubic members cannot be linked under \eqref{eq:distinct}.

By K\"unneth and the ambient projectors, it suffices to treat tensors
in normalized primitive cohomology. For each representative the first
fundamental theorem for \(\SO\) \cite{Weyl} gives a spanning set of
invariants by taking tensor products of inverse pairings and determinant
tensors and permuting positions. For different representatives one takes
the tensor product of the invariant spaces. The primitive diagonal
represents the inverse pairing. Theorem~\ref{thm:det} supplies the
determinants and Proposition~\ref{prop:links} transports these classes
to the required positions. This proves the Hodge assertion by cycles
defined over the algebraic closure of \(K\).

By \eqref{eq:mt} the invariants of \(G_\ell(V)^\circ\) in the twisted
cohomology of the product are the scalar extensions of precisely these
spaces. Here all degrees are even and we twist each degree to weight
zero, so each nonprimitive factor is trivial. Given a \(G_K\)-fixed
class, represent it by a \(\Q_\ell\)-linear combination of cycles
over a common finite extension of \(K\). Pushing forward and dividing
by the extension degree yields \eqref{eq:tate}. The connected group
is reductive, so semisimplicity holds on restriction to a finite-index
normal subgroup. Averaging a splitting over the finite quotient and
undoing the Tate twist proves semisimplicity over \(K\).
\end{proof}

\begin{corollary}\label{cor:trans}
There is a set \(E\subset B(\bQ)\), finite in each bounded degree,
such that all finite products of \(S(t)\), \(t\in B(\C)\setminus E\),
satisfy the Hodge conjecture. They satisfy \eqref{eq:tate} and
semisimplicity for every prime \(\ell\) over every finitely generated
subfield of \(\C\) containing the parameters.
One may include powers of any one \(X(u)\), \(u\in B(\C)\setminus E\).
\end{corollary}
\begin{proof}
Take as \(E\) the algebraic parameters where at least one of the
two individual Hodge groups on normalized primitive cohomology is
smaller than the special orthogonal group. This set has the asserted
finiteness by Lemma~\ref{lem:ct}. For \(t\) transcendental over \(\Q\),
the point over \(\Q(t)\) is the generic point of the parameter line.
The absolute Galois group of \(\Q(t)\) surjects onto the arithmetic
fundamental group of \(B\), by normality of \(B\). Thus the individual
groups are full by Proposition~\ref{prop:geom} and \eqref{eq:mt}.

Apply Lemma~\ref{lem:graph} to the chosen members. All links between
distinct members are between surfaces and are treated by
Proposition~\ref{prop:links} over the chosen finitely generated field.
The proof of Theorem~\ref{thm:bounded}\textup{(i),(ii)} applies with
that field in place of a number field. In particular the transcendental
surface parameters may satisfy algebraic relations among themselves.
\end{proof}

\begin{corollary}\label{cor:jump}
Let \(Y\) be a smooth complex member of either pencil. Let \(T_Y\)
be the orthogonal complement of the rational classes of type
\((0,0)\) in \(V_Y\). If \(\End_{\rm Hdg}(T_Y)=\Q\), then every
power of \(Y\) satisfies the Hodge conjecture.
\end{corollary}
\begin{proof}
The rational classes in question are algebraic by the Lefschetz
\((1,1)\) theorem or by the degree-four theorem for cubic fourfolds
\cite{Zucker}. Their span is nondegenerate by polarization. A basis
and its intersection matrix give an algebraic projector onto it.
Contract the determinant of Theorem~\ref{thm:det} against the exterior
product of the basis. The result is a nonzero algebraic determinant
of \(T_Y\). Any proper Hodge summand of \(T_Y\) would either be of
type \((0,0)\) or have an orthogonal complement of that type, since
\(h^{1,-1}=1\). Thus \(T_Y\) is simple. Applying Zarhin's theorem
\cite{Zarhin} to the K3-type structure \(T_Y(-1)\) gives Hodge group
\(\SO(T_Y)\).
The invariant-theoretic argument applies in either parity. For a
quartic of Picard number \(\rho\), the rank of \(T_Y\) is \(22-\rho\),
which is even when \(\rho\) is even.
\end{proof}

\section{Separating rational parameters by inertia}\label{sec:sieve}

For Theorem~\ref{thm:density} we need a single set of density one
on which \emph{every} pair of distinct parameters can be distinguished.
Consider a reduced fraction \(a/n\) in the quartic pencil. Away from a
fixed finite set of primes, a prime dividing \(a\), \(a-n\) or \(n\)
to order one gives projective inertia of order \(27\), \(2\) or \(36\),
respectively. Thus the sequence of inertia orders separates the
simple prime factors of the three integers. We shall see that the
remaining prime powers are usually small enough to recover the
fraction.

\subsection{The local orders}
Write \(m_{Y,c}\) for the order of geometric local monodromy at
\(c\) in the projective linear group of the normalized primitive space.
The orders are
\[
\begin{array}{c|ccc}
 Y &0&1&\infty\\ \hline
 S&27&2&36\\
 X&32&2&48 .
\end{array}
\]
At zero the spectrum in \eqref{eq:spectra} contains both \(1\) and
a primitive \(e^{r+1}\)-st root of unity. At infinity the quotients
of eigenvalues generate \(\mu_d\mu_{e^r}=\mu_{d e^r}\). Varying the first factor in \eqref{eq:spectra} gives a primitive
\(d\)-th root as a quotient, and varying the second gives a primitive
\(e^r\)-th root. Both spectra have distinct entries. At one the
local monodromy is a reflection.

\subsection{Fractional linear changes of parameter}
The three distinct orders in each row distinguish the three
punctures over a function field. Specialization then allows us to
treat several cubic fourfolds with the same determinant character.

\begin{proposition}\label{prop:orbit}
Let \(k\) be a number field and \(\mathcal G\) a finite set of distinct
elements of \(\mathrm{PGL}_2(k)\). For \(z\in\C\) consider the list
\begin{equation}\label{eq:orbit}
           S(g(z)),\quad X(g(z))\qquad(g\in\mathcal G).
\end{equation}
The joint Hodge group of the normalized primitive spaces is the
product of the individual special orthogonal groups in either of
the following cases.
\begin{enumerate}
\item \(z\) is transcendental over \(k\).
\item For a fixed \(b\), \(z\in\bQ\) has \([k(z):k]\le b\) and lies
outside a finite set depending only on \(k,\mathcal G,b\).
\end{enumerate}
In both cases all finite products of members of the list, with
repetitions allowed, satisfy the Hodge conjecture. They satisfy
the Tate conjecture and semisimplicity for every prime \(\ell\) over
every finitely generated subfield of \(\C\) containing \(k(z)\).
\end{proposition}
\begin{proof}
On \(B_{\mathcal G}=\bigcap_{g\in\mathcal G}g^{-1}(B_k)\) consider
the direct sum of the pullbacks of the two sheaves for a fixed
prime \(\ell_0\). Each projection of the geometric monodromy group
is the full orthogonal group by Proposition~\ref{prop:geom}.
If two factors belonged to the same diagonal block of its identity
component, they would come from the same pencil, by the argument
of Lemma~\ref{lem:graph} over \(\overline{\Q}_{\ell_0}\). The full
geometric group would preserve the line of intertwiners, as in
\eqref{eq:link}, so the two projective representations would be
isomorphic. For the pullback by \(g\), the only points with
nontrivial projective inertia are
\[
                    g^{-1}(0),\quad g^{-1}(1),\quad g^{-1}(\infty).
\]
The inertia orders recover the ordered triple and hence \(g\).
Thus the connected geometric group is the full
product. The connected arithmetic group is the same product since
it preserves each pairing. For transcendental \(z\) we can now apply
\eqref{eq:mt} over \(k(z)\).

The Lie algebra of the compact geometric image is an ideal in the
sum of the orthogonal Lie algebras. Each projection is nonzero by
the argument in Lemma~\ref{lem:ct}, so the ideal is the whole sum.
Applying \cite[Theorem~1.1]{CT} to this direct sum on
\(B_{\mathcal G}/k\) gives the same connected arithmetic group at
all but finitely many points of degree at most \(b\). We exclude
also the punctures and the finitely many coincidences
\(g(z)=g'(z)\) for \(g\ne g'\). Equation~\eqref{eq:mt} gives the
assertion about Hodge groups. The primitive diagonals and the
determinants of Theorem~\ref{thm:det} generate the invariant tensors.
The argument of Section~\ref{sec:products} then gives the Hodge
and Tate conjectures and semisimplicity.
\end{proof}

\begin{example}\label{ex:anharmonic}
The six transformations permuting \(0,1,\infty\) give
\[
 z,\quad 1-z,\quad 1/z,\quad 1/(1-z),\quad
 z/(z-1),\quad (z-1)/z .
\]
The two cubic determinants in each pair \(u,1-u\) are identical.
For each degree bound all twelve fibres in \eqref{eq:orbit} may
nevertheless be used together outside finitely many values of
\(z\). The assertion concerns one common value of \(z\) at a time.
\end{example}

\subsection{Inertia after specialization to rational points}\label{subsec:inertia}

Fix a prime \(\ell_0\). For \(t\in B(\Q)\) and \(q\ne\ell_0\), let
\(o_q(Y,t)\) be the order of the image of inertia at \(q\) in
\(\mathrm{PGL}(V_{Y,\ell_0}(t))\). There is a finite set \(\Sigma\)
of primes, containing \(2,3,\ell_0\) and independent of \(t\), such
that for \(q\notin\Sigma\)
\[
 o_q(Y,t)=
 \begin{cases}
 m_{Y,0}/\gcd(m_{Y,0},v_q(t))&v_q(t)>0,\\
 m_{Y,\infty}/\gcd(m_{Y,\infty},-v_q(t))&v_q(t)<0,\\
 2/\gcd(2,v_q(1-t))&v_q(1-t)>0,\\
 1&\text{otherwise}.
 \end{cases}
\]
We use only the sequence
\(\mathbf o(Y,t)=(o_q(Y,t))_{q\notin\Sigma}\).

To prove the formula, enlarge \(\Sigma\) so that both pencils extend
to smooth proper families away from the three sections over
\(\Z[1/\prod_{q\in\Sigma}q]\), and so that all three linear local
monodromy orders for each pencil are invertible there. Smooth proper
base change gives the last case. At a closed point of one section
take the strict henselization of the base surface and write \(z\)
for a local equation of the section. Here \(z\) is part of a regular system of parameters. If the
linear local monodromy has order \(n_0\), the cover \(y^{n_0}=z\)
is again regular and strictly henselian, with \(y\) replacing \(z\)
as a parameter.
At each finite level \(\ell_0^m\) of a stable lattice, pull back
the finite \'etale cover trivializing the representation off the
section. The normalization of the chart in this cover is finite
by excellence. At the generic point of \(y=0\) it is unramified,
since the new inertia generator acts by the \(n_0\)-th power
of local monodromy. Away from \(y=0\) the map is \'etale by construction.
Purity of the branch locus \cite[Tag~0BMB]{Stacks} now makes it
finite \'etale over the entire chart, hence trivial.
The descent action of \(\mu_{n_0}\) is therefore determined by
geometric inertia at the generic point of the section.

On the strictly henselian trait at \(q\) the rational parameter pulls
\(z\) back to a unit times a uniformizer to the power \(v\), where
\(v\) is the intersection multiplicity with the section. The unit
has an \(n_0\)-th root. A tame generator thus acts as the \(v\)-th
power of a generator of local monodromy. Taking the
inverse limit and passing to the projective group gives the formula.

\subsection{Simultaneous separation on countably many parameter lines}
For each nonzero squarefree integer \(D\) of either sign let
\[
 t_{S,D}(s)=1-Ds^2,\qquad
 t_{X,D}(s)=\frac{3}{3+Ds^2},\qquad s\in\Q_{>0}.
\]
The index \(0\) denotes the original parameter line, with
\(t_{S,0}(s)=t_{X,0}(s)=s\) for \(s\in\Q\). On each line we omit
the finitely many points at which either value lies outside \(B\).
All heights are taken in the coordinate \(s\).

\begin{proposition}\label{prop:separate}
There are sets \(\Omega_0\subset\Q\) and
\(\Omega_D\subset\Q_{>0}\), simultaneously for all \(D\), each of
density one with respect to the naive height, such that for each
\(Y=S,X\) the map
\[
                (i,s)\longmapsto\mathbf o(Y,t_{Y,i}(s)),
                       \qquad s\in\Omega_i ,
\]
is injective. One may also remove any finite set from each line.
\end{proposition}

The following elementary lemma lets us use estimates for two
fixed lines without any uniformity in their indices.

\begin{lemma}\label{lem:countable-selection}
Let \(A_i\), \(i\ge0\), be sets with heights such that each
\(A_i\) has \(\asymp_i R^2\) points of height at most \(R\).
Suppose that for each \(i,j\), including \(i=j\), the number of
pairs of distinct points in the disjoint union, one in \(A_i\)
and one in \(A_j\), related by a given symmetric relation and both
of height at most \(R\), is \(o_{i,j}(R^2)\). Then there are subsets
of density one in each \(A_i\) whose union contains no related
pair of distinct points.
\end{lemma}
\begin{proof}
For \(i<j\) choose \(R_{ij}\) so that the number of such pairs is
at most \(2^{-j}R^2\) for \(R\ge R_{ij}\). In \(A_j\), \(j>0\),
first remove all points of height at most
\(\max_{i<j}R_{ij}\). Among the remaining points, for every related
pair delete the point of greater height, or both if their heights
agree. A deletion up to height \(R\) can only arise from a pair
with both heights at most \(R\).

For fixed \(i\) and \(J>i\), the pairs with \(j\le J\) thus account
for \(o_{i,J}(R^2)\) deletions in \(A_i\). For each \(j>J\) the
bound \(2^{-j}R^2\) now holds for all \(R\), since for
\(R<R_{ij}\) no point left in \(A_j\) has height at most \(R\).
The upper limit of the number deleted in \(A_i\) divided by \(R^2\)
is at most \(\sum_{j>J}2^{-j}\), which tends to zero.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:separate}]
We count pairs with equal sequences for each pencil separately.
For \(s=a/n\) in lowest terms, \(n>0\), write
\(\mathrm{ht}(s)=\max(|a|,n)\). On the original line \(a,a-n,n\)
are pairwise coprime. If \(q\notin\Sigma\) divides one of them
to order one, the inertia order is the corresponding entry of
the first table. On the line indexed by \(D\ne0\), set
\[
 F_D(a,n)=Da^2+\kappa_Y n^2,
 \qquad
 \begin{array}{c|r|cc}
 Y&\kappa_Y&q\Vert F_D&q\Vert n\\ \hline
 S&-1&27&18\\
 X& 3&48&16 .
 \end{array}
\]
The last two columns give the inertia orders for \(q\notin\Sigma\)
with \(q\nmid D\). At such primes \(F_D\) and \(n\) are coprime.
Prime factors of \(a\) give even intersection multiplicity at \(1\) and hence
trivial projective inertia. A prime dividing \(n\) with valuation \(v\) gives multiplicity
\(2v\) at \(\infty\) for \(S\) and at \(0\) for \(X\).
At higher multiplicity the order divides the corresponding entry.

\paragraph{Repeated prime factors.}
Let \(\Pi=|a(a-n)n|\) on the original line and \(\Pi=|F_D(a,n)n|\)
on the other lines. In the latter case add the prime divisors of
\(D\) to the excluded set \(\Sigma\) for this count. Let \(J(s)\)
be the product of the full primary parts of \(\Pi\) at the excluded
primes and at all primes with \(q^2\mid\Pi\), each counted once.
For fixed \(0<\epsilon<1/8\) we have
\[
                    J(s)\le\mathrm{ht}(s)^\epsilon
\]
on a set of density one on each line.

To see this, among fractions of height at most \(R\) the number
for which a given nonexcluded \(q\) divides a form to order at least
two is \(O(R^2/q^2+R)\). For the quadratic form, \(n\) must be a
unit modulo \(q\), and Hensel's lemma gives at most two possible
residue classes for \(a/n\) modulo \(q^2\). Summing for
\(q_0<q\ll_D R\) gives \(O_D(R^2/q_0+R^2/\log R)\). Larger primes
cannot occur since each form is \(O_D(R^2)\) and is nonzero.
For a fixed finite set of primes the valuations are bounded off
a set of arbitrarily small upper density. The zero set
of a nonzero polynomial in \(\Z_q^2\) has Haar measure zero,
and any fixed congruence condition has its usual density among
integer pairs. Restriction to coprime pairs preserves the estimate
up to a constant, since these have positive density. Outside these
exceptions \(J(s)\) is bounded, so the claimed inequality fails
at only finitely many further points. Letting \(q_0\) tend to
infinity proves the claim. Adding finitely many primes to the
excluded set multiplies the bound by at most their product.

\paragraph{The original parameter.}
Let \(a/n,a'/n'\) be two retained points of height at most \(R\)
with the same sequence. Then
\[
     A_0=\frac{a}{a'},\qquad A_\infty=\frac{n}{n'},\qquad
     A_1=\frac{a-n}{a'-n'}
\]
all have height at most \(R^{2\epsilon}\). At a prime outside both
products \(J(s),J(s')\) the inertia order determines which form,
if any, the prime divides, and its valuation is one. At any
remaining prime the larger of the valuations of \(\Pi,\Pi'\)
is counted in at least one of the two products. It bounds the
absolute difference of the valuations of any corresponding forms.
Thus each reduced numerator and denominator divides \(J(s)J(s')\).

There are \(O(R^{12\epsilon})\) triples of ratios. Unless all three
ratios agree, the equation
\[
                  (A_0-A_1)a'=(A_\infty-A_1)n'
\]
determines at most one reduced fraction \(a'/n'\) and hence both
points. Equal ratios give identical points.

\paragraph{Two quadratic substitutions.}
Fix \(D,D'\ne0\), possibly equal. Excluding the primes dividing
either integer, the table again distinguishes the two forms at
simple prime divisors. The same argument gives
\[
 \mathrm{ht}(n/n'),\quad
 \mathrm{ht}\bigl(F_D(a,n)/F_{D'}(a',n')\bigr)
       \ll_{D,D'} R^{2\epsilon}.
\]
There are \(O_{D,D'}(R^{8\epsilon})\) choices for the two ratios.
Write the second as \(U/V\) in lowest terms, \(V>0\).
Fixing the ratios and \(n\) determines \(n'\), and leaves
\[
  (VDa)^2-UVDD'(a')^2
       =\kappa_Y VD\bigl(U(n')^2-Vn^2\bigr).
\]
If the right hand side vanishes, then
\(D(a/n)^2=D'(a'/n')^2\). Squarefreeness gives \(D=D'\), and
positivity gives \(a/n=a'/n'\).

Otherwise there are at most \(R^{o(1)}\) solutions, uniformly in
the ratios. To see this, write the equation as \(x^2-my^2=c\),
where \(x=VDa\), \(y=a'\), \(m=UVDD'\) and \(c\) is the right
hand side. All four integers are bounded by fixed powers of \(R\),
and \(mc\ne0\). For square \(m\) factorization and the divisor
bound give the estimate. Otherwise \(x+y\sqrt m\) generates one
of at most \(\tau(|c|)\) ideals of norm \(|c|\) in the ring of
integers of \(\Q(\sqrt m)\), by prime ideal factorization. Here \(\tau\) is
the divisor function. An imaginary quadratic field has at most six
units. In a real quadratic field both conjugates have absolute
value bounded above and below by powers of \(R\), since their
product is \(c\). The generators of a given ideal differ by units.
A real quadratic unit \(u\) with \(|u|>1\) satisfies
\(|u|\ge(1+\sqrt5)/2\) by its integral trace and norm.
This gives \(O(\log R)\) possible generators per
ideal. The divisor bound proves the estimate. Summing also over
\(n\le R\) gives \(O_{D,D'}(R^{1+8\epsilon+o(1)})\) pairs of
distinct points.

\paragraph{One parameter of each kind.}
On the original line impose also
\(\min(|a|,n)>\mathrm{ht}(s)^{2\epsilon}\). This excludes at most
\(O(R^{1+2\epsilon})\) fractions up to height \(R\). For any fixed
\(D\ne0\) and all sufficiently large retained points of the original
line, both \(a\) and \(n\) have a prime divisor of multiplicity one
outside \(\Sigma\) and the divisors of \(D\). Otherwise its
absolute value would be at most \(J(s)\prod_{q\mid D}q\).
For \(S\) the prime dividing \(n\) gives order \(36\), which divides
neither \(27\) nor \(18\). For \(X\) the prime dividing \(a\) gives
order \(32\), which divides neither \(48\) nor \(16\). Thus only
finitely many points of the original line can have a sequence in
common with a point on this fixed quadratic substitution.

\paragraph{Simultaneous separation.}
Since \(12\epsilon<2\) and \(1+8\epsilon<2\), the number of
coincidences within each line up to height \(R\) is \(o(R^2)\)
for either pencil. On each line first remove the higher point of
every such pair, and both in case of equality. Every removal below
height \(R\) comes from two points below that height, so the
remaining sets still have density one. On each of them both
sequences are now individually injective. In particular, for fixed
\(D\) the finitely many possible points of the original line just
found give only finitely many pairs with the line indexed by \(D\).

Enumerate the lines starting with the original one. Two distinct
points are related if their sequences agree for at least one of
the two pencils. The preceding counts verify the hypotheses of
Lemma~\ref{lem:countable-selection} on the remaining sets, which
proves the proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:density}]
Apply Proposition~\ref{prop:separate} after removing the inverse
images of \(E_1\) under both maps on each line, and put
\(\Omega=\Omega_0\). All individual Hodge groups are full.
By \eqref{eq:link} two linked members of the same pencil would
have isomorphic projective \(\Q_{\ell_0}\)-representations of
\(G_\Q\), hence the same sequence of inertia orders. This excludes
all links between distinct members, and injectivity also excludes
repetitions of a parameter on different lines. Lemma~\ref{lem:graph}
gives the product assertion. The proof of Theorem~\ref{thm:bounded}
applies without any further restriction on the chosen cubic parameters.
Finally, the values of \(\delta_Y\) in \eqref{eq:prescribed} are
\(Ds^2\) and \(D(3s/(3+Ds^2))^2\), respectively.
\end{proof}

\begin{remark}
One can combine all the quartic parameters of Theorem~\ref{thm:bounded}
for a fixed \(b\) with the rational cubic parameters of
Theorem~\ref{thm:density}. The independence of the cubics persists
over every finite extension, and Proposition~\ref{prop:links}
handles all links among the surfaces.
\end{remark}

\section{Fields of definition and products of determinants}\label{sec:descent}

Fix distinct members \(Y_i\), \(1\le i\le m\), of the two pencils
over a number field \(K\) containing their parameters. In this section
and the next we assume that each normalized primitive Hodge group is
the full special orthogonal group and that no two distinct cubic
fourfolds in the list are linked. The proof of
Theorem~\ref{thm:bounded}\textup{(i),(ii)} uses the square-class
condition \eqref{eq:distinct} only to ensure the second hypothesis.
These hypotheses hold for the collections in that theorem and in
Theorem~\ref{thm:density}. They also allow us to treat collections
in which all the determinant characters are trivial.
Write \(t_i\) for the parameter of \(Y_i\), \(r_i=\dim Y_i\)
and \(V_i=H^{r_i}_{\pr}(Y_i,\Q)(r_i/2)\), of rank \(N_i\).
Put \(\delta_i=1-t_i\) for a surface and
\(\delta_i=3t_i(1-t_i)\) for a fourfold. Set
\[
 L=K(\sqrt{\delta_1},\ldots,\sqrt{\delta_m}).
\]
Products in this section and the next allow arbitrary repetitions
of these members.

\begin{proposition}\label{prop:component}
For every prime \(\ell\) the determinant map identifies the component group
of \(G_\ell(\bigoplus_i V_i)\) with
\[
 \Gal(L/K)\ \lhook\joinrel\longrightarrow\ \{\pm1\}^m,\qquad
 g\longmapsto \bigl(g(\sqrt{\delta_i})/\sqrt{\delta_i}\bigr)_i .
\]
Every rational Hodge class on every product has a representative
over \(L\). Inside \(\bQ\), \(L\) is the smallest extension of \(K\) with
this property simultaneously for all products, allowing arbitrary
repetitions.
\end{proposition}
\begin{proof}
The image of the determinants is the constant finite group described by
Proposition~\ref{det:characters}. For their common kernel, identify
linked K3 spaces by the maps in Proposition~\ref{prop:links}.
An element whose determinants are all one respects each identification
by \eqref{eq:link}, since the associated character is the product
of two determinants. The same equations hold on the Zariski closure.
There are no links between distinct cubics. Thus that kernel is
exactly the product of diagonal special orthogonal groups of
Lemma~\ref{lem:graph} and \eqref{eq:mt}.

The cycle representatives for the pairings are defined over \(K\)
and those for the determinants over \(L\). The class of each K3
intertwiner is fixed over \(L\), so averaging a cycle representing it
over a finite Galois extension of \(L\) gives a cycle over \(L\)
with the original class. This proves sufficiency by the tensor
description in Section~\ref{sec:products}. Conversely a field
over which all classes are represented must fix a nonzero
determinant on \(Y_i^{N_i}\) for each \(i\), so must contain \(L\).
\end{proof}

\subsection{Classes requiring every coordinate}
A strict coordinate subproduct of \(\prod_{j=1}^n Z_j\) is the
product of the \(Z_j\) indexed by a proper subset of
\(\{1,\ldots,n\}\), even if some \(Z_j\) are equal.
For each \(i\), on fewer than \(N_i\) copies of \(Y_i\) every
Hodge class is fixed by the full orthogonal group on \(V_i\),
acting trivially on ambient cohomology. This follows by the first
fundamental theorem since a determinant requires \(N_i\) primitive
positions. The action preserves cup product, as the product of
two primitive classes is their pairing times the point class and
cup product with the hyperplane class kills primitive middle cohomology.
A reflection fixes the algebra generated from strict
subproducts of \(Y_i^{N_i}\) but negates its determinant.

Over \(K\) there is a further phenomenon. A relation among the
quadratic characters may require many different determinants at once.

\begin{corollary}\label{cor:relations}
Assume the primitive Hodge group of the distinct members is the full
product. Suppose that \(\prod_i\delta_i\) is a square in \(K^\times\)
and that no nonempty proper subproduct is a square. There is a
cycle over \(K\) on
\[
            Z=\prod_{i=1}^m Y_i^{N_i}
   \qquad\text{of codimension}\qquad \sum_{i=1}^m r_iN_i/2
\]
whose class, for every prime \(\ell\), lies outside the algebra generated
by pullbacks of \(G_K\)-fixed Tate classes on strict coordinate
subproducts. Such examples exist over \(\Q\) with arbitrarily many
distinct members and either pencil in any prescribed position.
\end{corollary}
\begin{proof}
Take the external product of the cycles of Remark~\ref{rem:sign}.
Its character is trivial. Normalized transfer from \(L\) gives
the required cycle over \(K\) with nonzero class.

On connected invariants the product of orthogonal groups acts
through its quotient \(\{\pm1\}^m\). Its characters are indexed by
subsets \(I\) of the members, a determinant occurring in the factors
indexed by \(I\) with odd multiplicity. By
Proposition~\ref{prop:component}, a character can contribute to
\(G_K\)-invariants only if \(\prod_{i\in I}\delta_i\) is a square.
These are exactly the empty set and the full set. A strict coordinate
subproduct has fewer than \(N_i\) positions for at least one member,
so the full character is absent there. Its fixed classes are therefore
invariant under every reflection. Products and pullbacks preserve
that property, whereas the cycle constructed above changes sign
under a reflection in any one factor group.

For \(m\geq2\) choose distinct primes \(p_1,\ldots,p_{m-1}\)
and take \(D_i=p_i\) for \(i<m\), \(D_m=\prod_{i<m}p_i\).
These give a minimal relation, including when \(m=2\) and both
labels coincide. Use distinct parameters from
Theorem~\ref{thm:density} on the indicated lines. For \(m=1\)
use \(D_1=1\).
\end{proof}

For example, the relation \(2\cdot3\cdot6=6^2\) gives the class
of codimension \(21+21+44=86\) mentioned in the introduction.
After adjoining \(\sqrt2,\sqrt3\) all three individual determinant cycles
are defined. Thus the example distinguishes generation over \(\Q\)
from generation over \(\bQ\), even though the cycle itself is a
product after scalar extension.

\section{Compatible representatives in the Chow ring}\label{sec:ring}

For a product \(Z\) of the members fixed in Section~\ref{sec:descent}
we consider the cycle class map from \(\CH^*(Z_L)\) to the ring of
rational Hodge classes \(\Hdg^*(Z)\).
For a complex K3 surface, Yin \cite{Yin} proved that
finite-dimensionality of its motive is equivalent to injectivity of
the cycle class map on the subrings generated by divisors and pairwise
diagonals on all powers. For the quartics of Theorem~\ref{thm:bounded}
these subrings cease to account for all Hodge classes on the
twenty-first power. We extend the injectivity to rings containing
determinant cycles and, on mixed products, correspondences between
isogenous surfaces.

\begin{theorem}\label{thm:sections}
For the fixed finite collection, the maps
\(\CH^*(Z_L)\to\Hdg^*(Z)\) have simultaneous sections for all
products \(Z\). They commute with pullback and pushforward by
coordinate projections, permutations and diagonals. Their images
are stable under \(\Gal(L/K)\). In particular, on the lines
\eqref{eq:prescribed} with \(D=1\) in Theorem~\ref{thm:density},
the sections may be taken over \(\Q\).
\end{theorem}

\subsection{Relations among the tensors}
For each \(Y_i\) let \(P_i\) be its normalized primitive motive over
\(L\), as in Section~\ref{sec:relative}. First restrict \(i\) to one
representative of each linked class. Consider the rational spans of
the morphisms obtained by composition and tensor product from the
pairings, their inverses, the maps
\(\omega_i:\one\to P_i^{\otimes N_i}\) of Remark~\ref{rem:sign}
and their transposes, permutations and identities.
Write \(\nu_i=\omega_i^t\omega_i\).

\begin{lemma}\label{lem:faithful}
On tensor products of the \(P_i\), realization identifies these
spaces of morphisms with the intertwiners for \(\prod_i\SO(V_i)\).
\end{lemma}
\begin{proof}
By the perfect pairings we may turn every input into an output.
Surjectivity is the first fundamental theorem. It remains to check that every
linear relation holds in Chow motives.

A contraction of the pairing against its inverse gives \(N_i\)
since realization is faithful on scalars. By \eqref{eq:two}, two
copies of \(\omega_i\) can be replaced by a linear combination of products
of inverse pairings. Identifying the second set of \(N_i\)
outputs with inputs gives \(\omega_i \omega_i^t=\nu_i\Alt_{N_i}\).
Contracting two outputs of a single determinant gives zero
in Chow by the symmetry of the pairing and antisymmetry of the determinant.
After these operations each tensor contains at most one determinant
per representative. In realization a reflection in \(V_i\) detects
whether \(\omega_i\) occurs. Splitting a putative relation by these signs
allows us to assume that the same set of determinants occurs in
every term.

Tensor the relation with one extra copy of every determinant in
this set. Eliminating the pairs leaves a relation involving only
pairings. The second fundamental theorem for the orthogonal group
\cite{LZ,Weyl} generates such relations by the alternating sums of
matchings between two sets of \(N_i+1\) positions, with the other
positions paired. Each sum vanishes in motives, since turning one
set of outputs into inputs gives a multiple of \(\Alt_{N_i+1}=0\)
on \(P_i^{\otimes(N_i+1)}\). For different representatives the
kernel of the tensor product of the linear maps is the sum of
the kernels in the individual factors tensored with the other
domains. This proves the enlarged relation in Chow. Contracting
the extra determinants with their transposes multiplies the
original relation by a product of nonzero \(\nu_i\), as required.
\end{proof}

\subsection{Isometries of the primitive motives}
For each remaining surface choose a rational Hodge isometry from
the primitive space of its representative. For motivic isometries
of K3 surfaces see also Fu--Vial \cite{FV}.

\begin{lemma}\label{lem:polar}
The chosen isometry lifts over \(L\) to an isometry \(U:P_i\to P_j\)
of normalized primitive Chow motives. It can be chosen to transform
under \(\Gal(L/K)\) by the product of the two determinant characters.
\end{lemma}
\begin{proof}
Proposition~\ref{prop:links} and transfer give a lift over \(L\).
Project to the character specified there by averaging its translates
with that sign. The projected lift \(\widetilde\phi\) has the chosen realization,
as can be checked by \'etale comparison. The self-transpose endomorphism
\(n=\widetilde\phi^{\,t}\widetilde\phi-1\) is homologically trivial and hence nilpotent by
Theorem~\ref{thm:det} and Kimura nilpotence. The finite binomial
series defines
\[
                        U=\widetilde\phi(1+n)^{-1/2}.
\]
Its realization is unchanged, and \(n\) is invariant, so the
character is preserved. We have \(U^tU=1\). The complementary
idempotent \(1-UU^t\) has zero realization and hence is zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sections}]
Adjoin the chosen isometries and their inverses to the morphisms of
Lemma~\ref{lem:faithful}. Conjugating by the chosen maps reduces
any relation to that lemma, so realization remains faithful.
Taking direct sums and Tate twists preserves faithfulness here.
The primitive motives have weight zero after normalization,
and the resulting morphisms preserve the total Tate twist.
By Lemma~\ref{lem:graph} they realize every Hodge morphism
between the resulting objects.

It remains to describe multiplication and trace on \(h(Y_i)\).
The Chow--K\"unneth decomposition by cohomological degree is
multiplicative in the sense of Shen and Vial \cite[Definition~8.1]{SV}.
For K3 surfaces this follows from the small diagonal formula of
Beauville and Voisin \cite{BV}, with degree-one class \(H^2/4\).
For cubic fourfolds it is \cite[Theorem~2.7, p.~1079]{FLV}.
In decomposition (10) there, the middle projector is the sum of
the ambient middle projector and our primitive projector.
The identities descend to the field of definition of the cycles
by spreading out the rational equivalences, specializing at a
closed point and applying normalized transfer.

On the ambient summands multiplication is given by powers of \(H\).
To check that \(H\) annihilates the primitive summand in Chow motives,
let \(\iota:Y_i\hookrightarrow\PP^{r_i+1}\) be the embedding and
\(p\) the primitive projector. For any smooth projective \(W\), take
\(\alpha\in\CH^*(W\times Y_i)\) in the image of \(\id\otimes p\).
The projective bundle formula recovers \((\id_W\times\iota)_*\alpha\)
from its components
\[
   (\operatorname{pr}_W)_*(\alpha\cdot H^a),\qquad 0\le a\le r_i+1,
\]
where \(H\) is pulled back from \(Y_i\). They vanish because
\(p^t=p\) and \(p_*H^a=0\). Pulling back and using the
self-intersection formula gives \(dH\cdot\alpha=0\), with
\(d=\deg Y_i\). Taking \(W=Y_i\) and \(\alpha=p\) proves the
claim for correspondences.

By multiplicativity the product of two primitive summands lands
in top degree, where the trace identifies it with the pairing.
Thus multiplication, the unit and the trace belong to the indicated
spaces of morphisms, as do the perfect pairing on the whole motive
and its inverse.

Taking the inverse of realization on these spaces, from the tensor
unit to the appropriately twisted products, gives the claimed sections.
Products, projections and diagonals are expressed by the maps just
listed and their adjoints, so the sections respect these operations.
Galois acts on each generating morphism through a sign,
which proves stability of their spans.
\end{proof}

\subsection{The determinant over a number field}

For a product \(Z\) let \(R^*(Z_L)\subset\CH^*(Z_L)\) be generated by
the hyperplane classes, the diagonals between copies of the same
member and the following determinant cycles. For each member \(Y\) of
primitive rank \(N\) occurring at least \(N\) times, we include every
coordinate pullback of \(\omega_Y\) from \(N\) copies of \(Y\).
Here \(\omega_Y\) belongs to the alternating primitive Chow summand
of \(\CH^{Nr/2}(Y_L^N)\), with \(r=\dim Y\), as in Remark~\ref{rem:sign}.
By Theorem~\ref{thm:det} this summand is a line, so the ring is
independent of the choices of generators. It is stable under
\(\Gal(L/K)\) by Remark~\ref{rem:sign}.

\begin{corollary}\label{cor:ring}
For pairwise unlinked members, the cycle class maps give isomorphisms
\[
 \begin{aligned}
 R^*(Z_L)&\xrightarrow{\ \sim\ }\Hdg^*(Z),\\
 R^*(Z_L)^{\Gal(L/K)}\otimes_{\Q}\Q_\ell&\xrightarrow{\ \sim\ }
 \bigoplus_a H^{2a}_{\et}(Z_{\overline K},\Q_\ell(a))^{G_K}.
 \end{aligned}
\]
In particular, for a quartic \(S=S(t)\) as in
Theorem~\ref{thm:bounded} over \(K\), the Tate ring on every power
is generated by hyperplane classes and pairwise diagonals if \(1-t\)
is nonsquare in \(K\). If \(1-t\) is a square, one must adjoin the
determinant on \(S^{21}\) and its pullbacks to higher powers.
\end{corollary}
\begin{proof}
Each member is its own representative. All generators of \(R^*(Z_L)\)
belong to the image of the sections constructed in
Theorem~\ref{thm:sections}. The inverse primitive pairing is represented by
\[
 \Delta_Y-\frac{1}{\deg Y}\sum_{a=0}^r H^{r-a}\times H^a .
\]
Thus Weyl's theorem gives surjectivity onto \(\Hdg^*(Z)\), and
faithfulness on the image gives injectivity. Over \(L\) the algebraic
Galois group is connected by Proposition~\ref{prop:component}.
Equation~\eqref{eq:mt} and comparison therefore identify this ring,
after scalar extension, with the \(G_L\)-invariants. Taking
\(\Gal(L/K)\)-invariants gives the second isomorphism.
For the projection \(f:Z_L\to Z\) one has
\(f^*f_*=\sum_{\sigma\in\Gal(L/K)}\sigma^*\) and \(f_*f^*=[L:K]\).
Thus invariant Chow classes descend uniquely to \(K\).

For one such quartic the algebraic Galois group on \(V_S(t)\) is
the full orthogonal group in the nonsquare case and its special
orthogonal subgroup in the square case. In the first case only
pairings are needed. In the second the reflection argument of
Section~\ref{sec:descent} shows that the determinant is indispensable
on the twenty-first power.
\end{proof}

\subsection{Simultaneous choices over the rationals}

\begin{proof}[Proof of Theorem~\ref{thm:split}]
We first explain how the construction works for an infinite collection
of rational fibres. Suppose the hypotheses of
Section~\ref{sec:descent} hold for every finite subcollection and
that each \(\delta_i\) is a square in \(\Q\). Thus \(L=\Q\) throughout.
Choose once and for all one member of each linked class and a
determinant generator for its primitive motive. For every other
member of the class choose an isometry from the representative
as in Lemma~\ref{lem:polar}, applied to this pair alone.

For a given product adjoin to its finite list of members the chosen
representatives of their classes. Apply Theorem~\ref{thm:sections}
to the enlarged list with these choices. Enlarging the list gives an inclusion of the corresponding
spaces of morphisms. The two lifts of any class coincide by
faithfulness on the larger space. Applying this observation to the union of two lists
gives compatibility for all finite products.

For \textup{(i)}, the map \(m\mapsto 1-m^2\) is injective on the
integers \(m\ge2\). Only finitely many images belong to \(E_1\).
Theorem~\ref{thm:bounded} applies to the remaining surfaces and
\(\delta_S(1-m^2)=m^2\). The preceding construction gives the assertion.

For \textup{(ii)}, both characters split if \(1-t=a^2\) and \(3t=b^2\).
The conic \(3a^2+b^2=3\) gives the parameters in \eqref{eq:prime}, with
\[
       1-t_p=\left(\frac{p^2-3}{p^2+3}\right)^2,\qquad
       3t_p=\left(\frac{6p}{p^2+3}\right)^2.
\]
All \(t_p\) lie in \(B(\Q)\) and decrease strictly for \(p\ge5\).
Omit the primes in the finite set \(\Sigma\) of
Section~\ref{subsec:inertia} and those for which \(t_p\in E_1\).
Lemma~\ref{lem:ct} gives the full group on each primitive space.

Consider two remaining primes \(p>q\). At \(p\) we have
\(v_p(t_p)=2\), whereas \(0<q^2+3<p^2\) gives \(v_p(t_q)=0\)
or \(-2\). In the former case \(v_p(1-t_q)\) is even. Section~\ref{subsec:inertia} now gives
\[
\begin{array}{c|cc}
 z & o_p(S,z) & o_p(X,z)\\ \hline
 t_p & 27 & 16\\
 t_q\quad(p\nmid q^2+3)&1&1\\
 t_q\quad(p\mid q^2+3)&18&24 .
\end{array}
\]
Linked members would have projectively isomorphic Galois
representations by \eqref{eq:link}, hence equal orders in the
corresponding column. This excludes every link between distinct
members of either pencil. In particular the surfaces are pairwise
non-isogenous. Lemma~\ref{lem:graph} excludes links across the two
pencils and gives the asserted product of Hodge groups. By
Proposition~\ref{prop:component} the algebraic Galois group is
connected, so \eqref{eq:mt} gives the equality for every \(\ell\).

The absence of links and the equality \(L=\Q\) allow us to apply
Corollary~\ref{cor:ring} to every finite product. Its rings are the
images of the compatible sections constructed above.
\end{proof}

\section{Hilbert schemes and Fano varieties of lines}\label{sec:associated}

The correspondences below are defined over the field of the
parameters. This allows us to use them for the full group \(G_K\)
in \eqref{eq:tate}.

\begin{proposition}\label{prop:associate}
Let \(S\) be a smooth projective surface and \(X\) a smooth cubic
fourfold over a number field. The motive of the Hilbert scheme
\(S^{[n]}\) is a summand of a sum of Tate twists of motives of
powers of \(S\). For the variety \(F(X)\) of lines on \(X\) there
is a split injection
\[
       h(F(X))\otimes\LL^2\longrightarrow h(X^{[2]}).
\]
In turn \(h(X^{[2]})\) is a summand of the sum of \(h(X^2)\)
and the \(h(X)\otimes\LL^a\), \(1\le a\le3\).
\end{proposition}
\begin{proof}
For the first assertion use de Cataldo--Migliorini
\cite[Theorem~6.2.1]{DM}. The correspondences for a partition of
length \(k\) record a length-\(n\) subscheme and an ordered tuple
of \(k\) support points with the prescribed multiplicities, taking
closure and then invariants under permutations of equal parts.
These incidences and the averaging projectors are defined over
the ground field. Their inverse identities with rational coefficients
can be checked over \(\C\) by the same specialization and transfer
argument as in Section~\ref{sec:ring}.

For the assertion about lines see also Laterveer \cite{Laterveer}.
Write \(\mathbb G=\Gr(2,6)\), with
tautological bundle \(\mathcal E\), and let \(F=F(X)\) be the zero locus
of the restriction of the cubic to the universal line, a section
of \(\sym^3 \mathcal E^\vee\). This section is regular and \(F\) is smooth.
On any such line the four normal partial derivatives of
the cubic are quadrics without a common zero, by smoothness of
\(X\). Their span contains two coprime quadrics. Multiplying these
by all linear forms spans the four-dimensional space of cubics on
the line, which proves surjectivity of the differential.

Let \(p_0:J=\PP_{\mathbb G}(\sym^2 \mathcal E^\vee)\to \mathbb G\) parametrize lines in the
fibres of the bundle, with tautological line \(\OO_J(-1)\).
Multiplication by the universal quadratic embeds
\[
        \mathcal K=\OO_J(-1)\otimes p_0^*\mathcal E^\vee
              \lhook\joinrel\longrightarrow p_0^*\sym^3 \mathcal E^\vee .
\]
The image of the cubic section in the quotient bundle vanishes exactly on \(X^{[2]}\). A length-two
scheme spans a unique line, also in the tangent case, and containing
that scheme means divisibility of the restricted cubic by its
quadratic. These constructions commute with base change, since
linear forms evaluate surjectively on any length-two scheme.
The Hilbert square is smooth of dimension eight and hence has
codimension two in \(J\). Over \(F\) the cubic vanishes identically.
The exact sequence of normal bundles gives
\[
      F\xleftarrow{\,p\,} J|_F \xrightarrow{\,i\,} X^{[2]},
             \qquad N_{J|_F\,/\,X^{[2]}}\simeq\mathcal K|_{J|_F}.
\]
Equivalently \(J|_F\) is the zero scheme of the resulting section
of \(\mathcal K\) on \(X^{[2]}\), of the expected codimension two.
On each plane fibre of \(p\), \(c_2(\mathcal K)\) has degree one.
Self-intersection and the projection formula yield
\[
       p_* i^* i_* p^*(\alpha)
         =p_*\big(c_2(\mathcal K|_{J|_F})\,p^*\alpha\big)=\alpha .
\]
The same computation after product with any smooth projective
variety proves the identity of correspondences. Finally the natural
map \(\mathrm{Bl}_{\Delta}(X^2)\to X^{[2]}\) has degree two.
Pullback followed by half the pushforward is the identity.
The blowup formula gives the asserted summands.
\end{proof}

\begin{proof}[Completion of Theorems~\ref{thm:bounded} and~\ref{thm:density}]
Tensoring the retractions of Proposition~\ref{prop:associate} reduces
any product with the additional factors to a summand of a finite
sum of twists of products already treated. The injections and
retractions are algebraic over the field containing the parameters.
Thus Hodge classes and fixed Tate classes lift to those products
and their cycle representatives project back. Semisimplicity and
finite-dimensionality pass to summands. This proves
Theorem~\ref{thm:bounded}\textup{(iii)} and the same extension for
the sets of Theorem~\ref{thm:density}.
\end{proof}

\section*{AI use disclosure}
The author used OpenAI's Codex to develop arguments, check calculations
and references, and draft and revise the manuscript.

\end{document}